%% file: erdos_expanded.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs,graphicx,tabularx,placeins}
\usepackage[table]{xcolor}
\definecolor{proved}{HTML}{EBFCE8}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{vol}_d}
\title{Expanded Version of \textquotedblleft{}Erd\H{o}s's 1974 distance-product volume problem resolved: the ball is always the unique maximizer in $d\ge2$\textquotedblright{}}
\author{Dave Goel}
\date{\small First version: November 19, 2026. This version: December 3, 2026.}
\begin{document}
\maketitle

\noindent{\small\textbf{NOTE:} This is an expanded version of the more focused article~\cite{short}: \mbox{\url{https://hexagonmath.org/2611.00700}}}\par\medskip

\begin{abstract}
We consider the set of all points of $\R^d$ whose distances to $n$ given
points have product at most one. Erd\H{o}s (1974) asks how large its volume can be.
We show that in every dimension $d\ge3$, and for every integer $n\ge1$,
this volume is at most that of the unit ball.
Equality holds only and exactly when all $n$ given points coincide.
This completely answers Erd\H{o}s's question; in the plane, the same
statement is P\'olya's theorem of 1928.
In fact we settle a more general problem, with weighted points.
Our theorem also shows that the two-point counterexample in dimension
three, reported by Erd\H{o}s in 1976 and repeated in 2018 and 2026,
cannot exist.
We also prove a sharp stability estimate: for each fixed $d\ge3$, if
such a set falls short of the maximal volume by a small fraction $D$, it
still contains a ball of radius at least $1-(1/(d-2)+o(1))D$ as $D$
tends to zero, uniformly in the number, weights and positions of the
points. The same holds for every compactly supported probability
measure in place of the points. Two equally weighted points approaching
each other show that the coefficient $1/(d-2)$ cannot be lowered.
Finally, the product of the distances is at most one exactly when their
geometric mean is at most one, and we ask what happens when the geometric
mean is replaced by the weighted power mean of order $p$. We show that the
same volume bound holds for all placements exactly when $p\ge2-d$, and
that in this range equality again requires coincident points. For
$p\ge2-d$ we deduce the bound from the weak estimate of Tang and Wang;
for $p<2-d$ the polarization theorem of Erd\'elyi and Saff gives placements
that violate it. We prove the equality statement at the endpoint $p=2-d$
directly, and for $p<2-d$ we compute the leading term of the excess volume
of the region of two nearby points. The results of the focused version are verified in Lean.\footnote{\raggedright Theorems~\ref{thm:volume} and~\ref{thm:radius} are proved in Lean~4 from Lean's three standard axioms and known results~\cite{proofguide}, checked with \texttt{lake comparator}, and registered on Palomar (\url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-29-000144&version=1}); Lean source: \url{https://github.com/david44hello/paper_erdos-1974-distance-product/tree/v1.94/lean}}
\end{abstract}

\par
\medskip

\section{The volume problem}

Fix a dimension $d\ge2$ and a number $n\ge1$. Place $n$ points $a_1,\ldots,a_n$, called marks, anywhere in $\R^d$; marks may coincide.
Let $E$ consist of the points $x$ for which $|x-a_1|\cdots|x-a_n|\le1$.
\emph{How large can the volume of $E$ be, and which placements of the $n$ marks attain the maximum?}
Erd\H{o}s's question dates from 1974; it is Problem~4.23 in the 2018 list of Hayman and Lingham~\cite[Problem~4.23, Tables~1--2]{hayman}.

If all $n$ marks lie at one point $a$, the product is $|x-a|^n$, and $E$
is the closed unit ball about $a$. We write $\omega_d$ for its volume;
thus $\omega_3=4\pi/3$. We prove that, in every dimension $d\ge3$ and for every $n$, the
largest volume of $E$ is $\omega_d$, and that every placement in which
the marks do not all coincide gives strictly less volume
(Theorem~\ref{thm:volume}). In fact we settle a more general problem:
Theorem~\ref{thm:volume} allows the marks to carry different weights.
Erd\H{o}s's problem is the case of equal weights.

\begin{figure}[!ht]
\centering
\includegraphics[width=.77\linewidth]{figures/two_regions.pdf}
\par\smallskip
{\small\begin{tabularx}{\linewidth}{l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X}
\toprule & The two marks coincide & The two marks are distinct\\ \midrule
Earlier status & \cellcolor[HTML]{D4D4D8}Ball volume $4\pi/3$ known; is it maximal? &
\cellcolor[HTML]{D4D4D8}A larger volume was reported, incorrectly, for a distinct pair\\
Theorem~\ref{thm:volume} & \cellcolor[HTML]{EBFCE8}Yes: maximum volume $4\pi/3$ &
\cellcolor[HTML]{EBA2A2}No: every distinct pair gives less\\
\bottomrule
\end{tabularx}}
\caption{Two marks in dimension three, drawn to the same scale. Left: the
marks coincide, and the region is the unit ball. Right: the marks are
$2.5$ units apart, and the region splits into two pieces whose combined
volume is less than that of the unit ball. The separation $2.5$ is our choice; Erd\H{o}s's report gave
no separation.}\label{fig:regions}
\end{figure}
\FloatBarrier

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}XX@{}}
\toprule
\textbf{Best result before this paper} & \textbf{New result}\\
\midrule
\multicolumn{2}{@{}p{\linewidth}@{}}{\emph{What is the largest volume of $E$, for $n$ marks in dimension $d\ge2$, and when is it attained?}}\\[.3em]
Known only for $d=2$ (P\'olya~\cite{polya}). Listed as open for $d\ge3$~\cite[Problem~4.23]{hayman}, \cite[abstract]{ferudun}. &
Fully resolved for all $d\ge2$ and $n\ge1$: the maximum is $\omega_d$, attained exactly when all marks coincide.\\[.4em]
\midrule
\multicolumn{2}{@{}p{\linewidth}@{}}{\emph{Can two distinct marks in dimension three give more volume than the unit ball?}}\\[.3em]
Reported possible, incorrectly. Erd\H{o}s wrote in 1976 that Piranian had a
counterexample~\cite{erdos}. Hayman and Lingham repeated this in
2018~\cite{hayman}, and Ferudun in 2026~\cite{ferudun}. &
No. Every pair of distinct marks gives volume strictly less than
$4\pi/3$. The reported counterexample does not exist.\\
\bottomrule
\end{tabularx}
\end{center}

To see how the dimension enters the problem, take two marks
at distance $2t$ from each other, with $0<t\le1$, and let $m$ be their
midpoint. A point on the line through the marks, at distance $s$ from
$m$, has distances $|s-t|$ and $s+t$ to the marks, with product
$|s^2-t^2|$. This product is at most one exactly when $t^2-1\le s^2\le t^2+1$.
Since $t^2\le1$, the left inequality always holds, so the product is at
most one exactly when $s\le\sqrt{1+t^2}$. So
along that line $E$ reaches to distance $\sqrt{1+t^2}$ from $m$, which
is more than one. A point at distance $b$ from $m$, on a line through
$m$ perpendicular to the first, has distance $\sqrt{b^2+t^2}$ to each
mark, with product $b^2+t^2$. So through the midpoint $m$ the region $E$
reaches sideways only to distance $\sqrt{1-t^2}$, which is less than one.
Separating the marks therefore makes the region longer along their line
and thinner across it at the middle, in each of the $d-1$ perpendicular
directions. Whether the volume grows or shrinks as a result depends on
the dimension.
\begin{itemize}\setlength{\itemsep}{1pt}
\item \emph{The real line, $d=1$.} For two marks, the greatest length is $2\sqrt2$,
attained when the marks are two units apart. Indeed, for $0\le t\le1$ the region
is a single interval of length $2\sqrt{1+t^2}$. Its length increases from two
when the marks coincide to $2\sqrt2$ when the marks are at $-1$ and $1$.
For $t>1$ the region splits into two intervals. Their total length is
\[
 2\bigl(\sqrt{t^2+1}-\sqrt{t^2-1}\bigr)
 =\frac{4}{\sqrt{t^2+1}+\sqrt{t^2-1}}<2\sqrt2.
\]
So separating the marks by more than two units makes the total length of the region smaller.
\item \emph{The plane, $d=2$.} The unit disc is the best region.
P\'olya proved in 1928 that, for every $n$ and every placement of the
marks, the area of $E$ is at most $\pi$, with equality only when all the
marks coincide~\cite[Satz~II, p.~280]{polya}.
\item \emph{Every dimension $d\ge3$.} The unit ball is the best region:
by Theorem~\ref{thm:volume}, the volume of $E$ is at most $\omega_d$,
with equality only when all the marks coincide.
\end{itemize}

In three dimensions, Erd\H{o}s at first expected the unit ball to have
the largest volume~\cite[\S4]{erdos}. A single mark always gives a unit
ball, so two marks are the first case in which the placement matters.

In 1976, Erd\H{o}s reported that Piranian had found a two-point counterexample to the claim that the unit ball maximizes volume in three dimensions~\cite[\S4, pp.~350--351]{erdos}.
Erd\H{o}s gave neither the configuration nor a volume calculation.
That report is incorrect: the counterexample cannot possibly exist. In the proof of Theorem~\ref{thm:volume}, we show that every pair of distinct marks gives volume strictly less than $4\pi/3$, the volume attained when the two marks coincide.
We know of no publication before the present paper that explicitly corrected Erd\H{o}s's report.
Hayman and Lingham repeated the report in 2018~\cite[Problem~4.23, p.~79]{hayman}.
Ferudun repeated it in 2026, in a summary of Hayman and Lingham's Problem~4.23~\cite[\S1.1, p.~1]{ferudun}.

Problem~4.23 asks a second question as well: whether $E$, when it is
connected, lies in a ball of radius two. Ferudun answered that covering
question, in every dimension~\cite[Theorem~1.1]{ferudun}. The present
paper concerns the volume question only.

We state Theorem~\ref{thm:volume} in the more general form, with weighted marks. Give each
mark $a_j$ a weight $w_j>0$, with the weights summing to one. The
product of the distances is replaced by their weighted geometric mean
$G$, which is compared with an arbitrary threshold $R>0$.
Erd\H{o}s's region is the case of equal weights $w_j=1/n$ and $R=1$,
because the product of $n$ distances is at most one exactly when their
geometric mean is at most one. Thus $E=E_1$ in the notation of the
theorem.

\begin{samepage}
\begin{theorem}\label{thm:volume}
Let $d\ge3$, let $a_1,\ldots,a_n\in\R^d$ with $n\ge1$, and let
$w_1,\ldots,w_n>0$ have sum one. For $R>0$ put
\[
 G(x)=\prod_{j=1}^n |x-a_j|^{w_j},\qquad
 E_R=\{x:G(x)\le R\}.
\]
Write $\omega_d$ for the volume of the unit ball in $\R^d$. Then
$\vol(E_R)\le \omega_d R^d$, with equality exactly when the $a_j$
coincide. In particular, for $d=3$, $w_j=1/n$ and $R=1$, the maximum
in Erd\H{o}s's problem is $4\pi/3$.
\end{theorem}
\end{samepage}

For equal weights and $R=1$, Theorem~\ref{thm:volume} answers
Erd\H{o}s's volume question in every dimension $d\ge3$: the largest
volume is $\omega_d$, and it is attained exactly when all marks lie at
one point.

We first treat two marks in dimension three, the case of the reported counterexample,
by applying P\'olya's planar theorem to each cross-section. We then give two proofs of
Theorem~\ref{thm:volume}: a direct proof by flux across level surfaces, which follows Talenti's rearrangement method~\cite{talenti}, and a second proof that combines electrostatics and isoperimetric geometry.
The second proof rests on Clark and Laugesen's moment theorem for Newtonian equilibrium measures~\cite[Theorem~1.1]{clark} and on the classical isocapacitary inequality; the volume bound also follows from a sharp weak estimate of Tang and Wang~\cite{tang}.
Neither paper mentions Erd\H{o}s's question. The later sections
treat the largest inscribed ball, first in dimension three and then in
every dimension $d\ge3$. The final section replaces the geometric mean of
the distances by a power mean.

\subsection*{Two marks in dimension three: a short proof}
Let the two marks be
distinct, and choose coordinates in which both lie in the horizontal
plane of height zero. Take a point at height $h$, and let $u$ and $v$
be the distances from its vertical projection onto the horizontal plane
to the two marks. The distances from the
point itself to the marks are $\sqrt{u^2+h^2}$ and $\sqrt{v^2+h^2}$, and
the square of their product is
\[
 (u^2+h^2)(v^2+h^2)=(uv+h^2)^2+h^2(u-v)^2.
\]
For a point of the region the left side is at most one. The right side is
at least $(uv+h^2)^2$, so $uv+h^2\le1$, that is, $uv\le1-h^2$.
Hence the region has no point at a height $h$ with $|h|>1$, and for $|h|<1$ its
horizontal slice at height $h$ lies in the planar region $uv\le1-h^2$.
Identify the horizontal plane with the complex plane, and let $F$ be the
monic quadratic polynomial whose zeros are the two marks. If $z$ is the
vertical projection of the point, read as a complex number, then
$uv=|F(z)|$. P\'olya's theorem~\cite[Satz~II, p.~280]{polya} states that, for a
monic polynomial $P$ of degree $n$ and every $R>0$, the region
$|P(z)|\le R$ has area at most $\pi R^{2/n}$, with equality only when
$P(z)=(z-c)^n$ for some complex number $c$. (In this statement $n$ is
the degree and $R$ is a bound on $|P|$; $R$ is not the threshold of
Theorem~\ref{thm:volume}.) For $P=F$, with $n=2$ and $R=1-h^2$, the planar region
$uv\le1-h^2$ has area at most $\pi(1-h^2)$, and strictly less because
the two marks are distinct. P\'olya's bound holds for the whole planar
region, including both pieces if the region is disconnected. It therefore
holds for the whole slice.
The slice of the unit ball at the same height has area exactly $\pi(1-h^2)$.
Integrating the slice areas over $-1<h<1$ shows that the region has volume
strictly below $4\pi/3$. Hence no
two distinct marks give as much volume as the unit ball.

Erd\H{o}s, Herzog and Piranian restate P\'olya's theorem for the open
region $|P(z)|<1$~\cite[p.~134]{planar}. For the two marks used here, the same bound follows from that form:
apply it to the monic quadratic $F(\sqrt R\,z)/R$, scale back, which multiplies the area by $R$, and note that the boundary $|F(z)|=R$ has area zero.
Indeed, write $z=x_1+ix_2$ with $x_1$ and $x_2$ real. For fixed $x_1$,
$|F(x_1+i x_2)|^2$ is a monic quartic polynomial in $x_2$, so it equals
$R^2$ at no more than four points of the vertical line through $x_1$.
Hence the boundary has area zero by Fubini's theorem.

\subsection*{Why the separated marks in Figure~\ref{fig:regions} give two pieces}
Write a point as
$(s,y)\in\R\times\R^2$ and put the marks at $(\pm t,0)$ with $t=5/4$.
The square of the product of the two distances is
\[
 (s^2-t^2)^2+2(s^2+t^2)|y|^2+|y|^4 .
\]
For fixed $s$ this expression increases with $|y|$, so it decreases along
the whole segment from $(s,y)$ to $(s,0)$ whenever $y\ne0$. On the axis the region occupies precisely
$3/4\le |s|\le\sqrt{41}/4$. Each point of the region can therefore be
joined inside the region to the mark on the same side of the plane $s=0$, first by the
transverse segment and then along the axis. No point of the plane $s=0$
belongs to the region, because there the expression equals
$(t^2+|y|^2)^2\ge t^4>1$. This plane separates the two halves.

\subsection*{First proof: flux across level surfaces}
The idea is to enclose $E_R$ in a larger set, a superlevel set of the
Newtonian potential of the marks, and to show that the volume of this
larger set is at most $\omega_dR^d$. When two marks lie at different
points, the larger set contains an open ball that $E_R$ misses, and this
gives the strict inequality.
At each mark $a_j$ place a point charge of size $w_j$; from now on we
also call the marks \emph{charges}. Write
$U(x)=\sum_j w_j|x-a_j|^{2-d}$, and set $U=+\infty$ at each charge.
The arithmetic--geometric mean inequality gives $U(x)\ge G(x)^{2-d}$
away from the charges. At a point of $E_R$ that is not a charge we have
$G\le R$, and the exponent $2-d$ is negative, so $U\ge G^{2-d}\ge R^{2-d}$.
At a charge $U$ is infinite. Hence $E_R\subset\{U\ge R^{2-d}\}$.

For $\lambda>0$ let $W(\lambda)=\vol\{U\ge\lambda\}$ and define
$r(\lambda)>0$ by $W(\lambda)=\omega_d r(\lambda)^d$. Thus $r(\lambda)$
is the radius of the ball that has the same volume as the superlevel set
$\{U\ge\lambda\}$. Each superlevel set is bounded and contains a
neighborhood of each charge. At a regular value $\lambda$, let $A(\lambda)$
denote the area of its boundary, the level surface $\{U=\lambda\}$. Because $U$ is
harmonic away from the charges,
\[
 \int_{U=\lambda}|\nabla U|\,dS=d(d-2)\omega_d.
\]
Indeed, merge charges that sit at the same point, and remove from the
superlevel set a small ball about each of the resulting charges. On the
level surface the outward normal derivative of $U$ is $-|\nabla U|$.
Through each small sphere, in the direction of the normal that points toward
its center, the term of $U$ that is singular at the center has flux
$d(d-2)\omega_d$ times the size of the charge at that center, and every
other term has flux zero. The sizes of the charges sum to one, so the
divergence theorem gives the identity.

For $0<\kappa\le\lambda<\infty$, call the set where $\kappa\le U\le\lambda$
a \emph{slab}. On every slab, $U$ is smooth and its critical set has
volume zero. To see this, note that $U$ is analytic and nonconstant
on the connected complement of the charges, so at least one of its partial
derivatives is not identically zero there. That derivative is again
analytic, so its zero set has volume zero; and this zero set contains the
critical set. The same argument applied to
$U-\lambda$ shows that each level set $\{U=\lambda\}$ has volume zero.
The coarea formula on the slab, applied away from the critical set, shows
that $W$ is locally absolutely continuous and that
$-W'(\lambda)=\int_{U=\lambda}|\nabla U|^{-1}\,dS$ for almost every $\lambda$.
By Sard's theorem, almost every $\lambda$ is a regular value. For almost every $\lambda$ we therefore have
\[
 (d\omega_d r(\lambda)^{d-1})^2\le A(\lambda)^2
 \le d(d-2)\omega_d\,(-W'(\lambda)).
\]
The first inequality is the isoperimetric inequality for the set
$\{U\ge\lambda\}$, whose volume is $\omega_d r(\lambda)^d$. The second is
the Cauchy--Schwarz inequality
$A(\lambda)^2\le\int_{U=\lambda}|\nabla U|\,dS\cdot\int_{U=\lambda}|\nabla U|^{-1}\,dS$,
combined with the flux identity and the formula for $-W'(\lambda)$.
Substituting $W=\omega_d r^d$, so that $-W'=-d\omega_d r^{d-1}r'$, and
cancelling gives $-(d-2)r^{1-d}r'\ge1$, that is, $(r^{2-d})'\ge1$ almost
everywhere.
As $\lambda$ decreases to zero the superlevel sets exhaust $\R^d$, so
$r(\lambda)^{2-d}\to0$. Since $W$ is locally absolutely continuous, so is
$r^{2-d}$, and integrating from zero to $\lambda$ yields
$r(\lambda)^{2-d}\ge\lambda$.
At $\lambda=R^{2-d}$ it follows that $r(\lambda)\le R$. Since $E_R$ lies in
$\{U\ge R^{2-d}\}$, this proves the volume bound. The same bound on the
superlevel set follows from Tang and Wang's sharp weak estimate
for densities~\cite[Theorem~1.1, $s=2$]{tang} by smoothing the point
charges and passing to the limit; see the deduction after Theorem~\ref{thm:power}.

It remains to treat equality. Suppose first that two marks lie at
different points $a$ and $b$. Consider the ray that starts at $a$ and points directly away
from $b$. At every point of this ray the distances to $a$ and to $b$ are
different. The compact set $E_R$ contains $a$. Let $y$ be the last point
of the ray that belongs to $E_R$. By continuity, $G(y)=R$. Because the distances
from $y$ to $a$ and to $b$ differ, the arithmetic--geometric mean
inequality is strict at $y$, so $U(y)>R^{2-d}$. A point on the ray just beyond $y$ therefore
has both $G>R$ and $U>R^{2-d}$, and by continuity both inequalities
hold on a small open ball about it. This ball lies in the superlevel set
but outside $E_R$. Thus $E_R$ has strictly smaller volume than
the superlevel set $\{U\ge R^{2-d}\}$, and hence volume strictly less
than $\omega_dR^d$. If instead all the marks coincide at $a$, then
$G(x)=|x-a|$ and $E_R$ is the ball of radius $R$ about $a$, of volume
exactly $\omega_dR^d$.
\qed

\subsection*{Second proof: combining electrostatics and isoperimetric geometry}
We treat $E_R$ and a ball of radius $R$ as conductors. Using Clark and Laugesen's logarithmic moment inequality, we show that,
when both conductors are held at unit potential, $E_R$ carries at most
as much charge as the ball. Newtonian capacity measures the charge that
a conductor carries at unit potential.
By the isocapacitary inequality, a region with at most the ball's capacity
also has at most the ball's volume.
The compact set $E_R$ contains a ball and hence has positive Newtonian
capacity. Let $c$ be the radius of a ball of the same capacity and
let $\nu$ be the Newtonian equilibrium probability measure of $E_R$,
the distribution of one unit of charge on $E_R$ that minimizes its Newtonian energy.
For a ball, this equilibrium measure is the uniform measure on its boundary sphere.
Applying Theorem~1.1(ii) of Clark and Laugesen~\cite{clark}, with
the origin moved to $a_j$, gives
$\int\log |x-a_j|\,d\nu(x)\ge\log c$. Multiplying by the weights $w_j$
and summing over $j$ gives
\[
 \log c \le \int_{E_R}\log G(x)\,d\nu(x) \le \log R.
\]
The second inequality holds because $G\le R$ on $E_R$.
The classical isocapacitary inequality
(see~\cite[\S1]{capacity}) gives $\vol(E_R)\le\omega_d c^d$.
That inequality is stated for bounded open sets. For a compact set, apply
it to bounded open neighborhoods of the set and take the infimum of their
capacities. Since Newtonian capacity is outer regular, this infimum is the
capacity of the compact set. We use the resulting inequality for compact
sets here and in the inradius argument below.

Since $c\le R$, the isocapacitary inequality gives the volume bound
$\vol(E_R)\le\omega_dR^d$. For the equality case, suppose $\vol(E_R)=\omega_d R^d$. Then $c=R$, so both inequalities in the last display are equalities.
Each inequality $\int\log|x-a_j|\,d\nu(x)\ge\log c$ enters the sum with a positive weight, so each of them is an equality as well. By Clark and
Laugesen~\cite[Theorem~1.1(iv)]{clark}, $E_R$ contains the entire
sphere of radius $R$ about
each $a_j$. Choose a unit vector $u$, and among the marks choose one, $a$,
for which $u\cdot a$ is largest. The point $a+Ru$ is at distance $R$ from
$a$. For every mark $b$ that lies at a different point we have
$u\cdot(a-b)\ge0$, and therefore
\[
 |a+Ru-b|^2=R^2+2R\,u\cdot(a-b)+|a-b|^2>R^2 .
\]
So if two marks lay at different points, the geometric mean $G(a+Ru)$
would exceed $R$. This contradicts the fact that $E_R$ contains the sphere
of radius $R$ about $a$.
\qed

\input{inradius}
\input{general_stability}
\input{power_means}

\section*{Discussion}
Extending P\'olya's planar theorem, we proved that in every dimension
$d\ge3$ the largest possible volume of the region is that of the unit
ball, attained only when all marks coincide. We generalized this result to weighted marks. Our proof
corrects Erd\H{o}s's 1976 report of a two-point counterexample in three
dimensions by showing that every pair of distinct marks gives strictly
less volume than the unit ball.
In every dimension $d\ge3$ we also showed that, as the volume approaches
its maximum, the worst possible fractional loss of inradius agrees to
first order with $1/(d-2)$ times the fractional loss of volume; in three
dimensions this coefficient is one. Finally, we replaced the geometric
mean by the weighted power mean of order $p$ of the distances, and showed
that the volume bound then holds for all marks and weights exactly when
$p\ge2-d$.

These results suggest several further questions. First, fix a dimension
$d\ge3$ and let $\varepsilon$ tend to zero. Among regions at threshold one
with at least $(1-\varepsilon)$ times the volume of the unit ball, the
sharp lower bound for the inradius is
$1-\varepsilon/(d-2)+o(\varepsilon)$. This is
Theorem~\ref{thm:radius} when $d=3$ and
Theorem~\ref{thm:all-dimensions} in general. What is the next term of
this expansion? Second, in each such
dimension, two equally weighted marks approaching one another attain this
first-order rate. Which other arrangements of marks attain it? Third, our
estimate fails in the plane. Already for two marks there, the fractional
loss of inradius is asymptotically the square root of the fractional loss
of area, which is much larger, as we saw after the proof of
Theorem~\ref{thm:all-dimensions}. For a fixed number of equally weighted
marks in the plane, what is the sharp bound on the fractional loss of
inradius as the fractional loss of area tends to zero?

\section*{Acknowledgments}
The author thanks George C. \c{T}urca\c{s} for helpful feedback on the presentation of this paper.
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}

%% file: inradius.tex
\section{The largest inscribed ball near maximum volume}
Theorem~\ref{thm:volume} gives the exact maximum volume in every
dimension $d\ge3$. We now ask how large a ball must still fit inside a
region whose volume is just below that maximum. In this section we prove
the following, in three dimensions. If the volume of the region falls short
of the maximum $\omega_3R^3$ by a small fraction, then the region still
contains a ball whose radius falls short of $R$ by at most the same
fraction, to first order. The coefficient one is sharp.
Theorem~\ref{thm:all-dimensions} below extends the estimate to every
dimension $d\ge3$, where the sharp coefficient is $1/(d-2)$.

The finitely many weighted marks may be replaced by any compactly
supported Borel probability measure $\mu$ on $\R^3$. We call $\mu$
a \emph{distribution of marks}.
The finite configuration in Theorem~\ref{thm:volume} corresponds to
$\mu=\sum_j w_j\delta_{a_j}$, where $\delta_a$ is the unit mass at $a$,
and $G_\mu$ below is then the weighted geometric mean $G$ of that
theorem. Set
\[
 G_\mu(x)=\exp\!\int\log|x-a|\,d\mu(a),\qquad
 E_R=\{x:G_\mu(x)\le R\},\qquad \exp(-\infty)=0 .
\]
The integral $\int\log|x-a|\,d\mu(a)$ is the decreasing limit, as
$M\to\infty$, of the continuous functions
$\int\max(\log|x-a|,-M)\,d\mu(a)$. Thus $G_\mu$ is a measurable
function and $E_R$ is a measurable set. The set $E_R$ is bounded because $\mu$ has compact support.
Write $\rho$ for the \emph{inradius} of $E_R$, the supremum of the radii
of balls contained in $E_R$, taking $\rho=0$ if none fits. Write $|A|$
for the volume of a set $A$, and define the fractional volume deficit by
$D=1-|E_R|/(\omega_3 R^3)$, where $\omega_3=4\pi/3$. Thus $D$ is the
fraction of the maximal volume that is missing, and $1-\rho/R$ is the
fraction of the maximal radius that is missing. At threshold one, the
argument with compact subsets given below shows that $|E_1|\le\omega_3$.
Rescaling does not change $D$. Hence $D\ge0$.

\begin{theorem}\label{thm:radius}
For each $R>0$,
\[
 \lim_{h\downarrow0}\ \sup_{\mu:\,0<D\le h}
 \frac{1-\rho/R}{D}=1 .
\]
The supremum ranges over all compactly supported probability measures
in $\R^3$, with no common bound on the radii of their supports. The same limit
holds if the supremum is taken only over finite sets of equally
weighted marks.
\end{theorem}

Here $h$ is the largest volume deficit allowed. The notation $h\downarrow0$ means that we lower this positive bound toward zero. As the missing fraction $D$ of the maximal volume shrinks to
zero, the missing fraction of the maximal radius is at most about $D$,
and the coefficient one in front of $D$ cannot be lowered.
In particular, given $\varepsilon>0$, every such region with sufficiently
small positive deficit satisfies $1-\rho/R\le(1+\varepsilon)D$.
Theorem~\ref{thm:all-dimensions} below gives the corresponding statement
in every fixed dimension $d\ge3$, with the coefficient $1/(d-2)$ in place of
one.

Under the dilation $x\mapsto x/R$ of space and of the marks, every
distance is divided by $R$. Thus $G_\mu$ and $\rho$ are divided by
$R$, and $D$ stays fixed. We prove Theorem~\ref{thm:radius} at $R=1$.

\subsection*{Two marks approaching one another}
We begin with the example that shows why the coefficient one cannot be
lowered. Move two equally weighted marks toward each other. Their region
approaches the unit ball. We first find the largest ball that fits
inside the region, and then compare the fractional loss of radius with the
fractional loss of volume. Figure~\ref{fig:ball} shows one position along the way, with the
marks $1.2$ units apart.

Put mass $1/2$ at each of $\pm t e_1$, where
$e_1=(1,0,0)$ and $0<t<1/\sqrt{2}$. The squares of the two distances
from a point $x$ to the marks have arithmetic mean $|x|^2+t^2$. The product
of the two distances is the geometric mean of these squares, so it is at
most $|x|^2+t^2$, and this is at most one when $|x|^2\le1-t^2$.
So the ball of radius $\sqrt{1-t^2}$ about zero lies inside $E_1$. Let $s$ be the
coordinate of a point along the line through the marks, measured from their
midpoint, and let $b$ be its
distance from that line. The square of the product of its distances to the
two marks is
\[
 (b^2+t^2)^2+2s^2(b^2-t^2)+s^4 .
\]
If $b^2>1-t^2$, then $b^2>t^2$ since $t^2<1/2$. Then the terms
$2s^2(b^2-t^2)$ and $s^4$ are nonnegative, so the expression is at
least $(b^2+t^2)^2$, which exceeds one because $b^2+t^2>1$. Thus all of $E_1$ lies in the
cylinder of radius $\sqrt{1-t^2}$ about the line through the marks, and
no ball inside that cylinder, wherever its center lies, has a larger
radius. This proves $\rho=\sqrt{1-t^2}$.

\begin{figure}[htbp]
\centering
\includegraphics[width=.90\linewidth]{figures/inscribed_ball_width.pdf}
\caption{Two marks $1.2$ units apart ($t=0.6$). The region consists of
the points whose distances to the two marks have product at most one.
A ball of radius $0.8$ fits inside it (left). The whole region fits
inside a cylinder of diameter $1.6$ about the line through the marks
(right). Any larger ball would be wider than this cylinder, wherever
its center lay, so $0.8$ is the largest possible radius.}\label{fig:ball}
\end{figure}
\FloatBarrier

Jasion and Magnucki~\cite[(2.2)--(2.4), (3.1)--(3.3)]{jasion} computed
the volume of this region and its meridian curve, that is, its outline in
a plane through both marks (Figure~\ref{fig:ball}, left). At threshold one,
their dimensionless focal parameter $k_c$ equals our half-separation $t$.
The leading term of the volume loss can also be
found from the equation of the boundary in spherical coordinates. For a unit
vector $\theta$ put $u=\theta\cdot e_1$, and let $r$ be the distance from
the origin to the boundary point in the direction $\theta$. Then
$(r^2+t^2)^2-4r^2t^2u^2=1$. This is a quadratic equation in $r^2$ with
exactly one positive root, namely
\[
 r^2=t^2(2u^2-1)+\sqrt{1-4t^4u^2(1-u^2)}
     =1+t^2(2u^2-1)+O(t^4)
\]
uniformly in $u$. Integrating in spherical coordinates, along each ray from $0$ to
$r(\theta)$, shows that the volume fraction $|E_1|/\omega_3$ is the
mean of $r(\theta)^3$ over the unit sphere. By the expansion above,
$r(\theta)^3=1+\tfrac32t^2(2u^2-1)+O(t^4)$.
The mean of $u^2$ over the unit sphere is $1/3$, so the mean of
$2u^2-1$ is $-1/3$, and hence $D=t^2/2+O(t^4)$. Also
$1-\rho=1-\sqrt{1-t^2}=t^2/2+O(t^4)$. Thus $(1-\rho)/D$ tends to one as $t\to0$, which gives the
lower bound for the supremum in Theorem~\ref{thm:radius}.

\begin{figure}[!ht]
\centering
\includegraphics[width=.80\linewidth]{figures/deficit_ratio.pdf}
\caption{Two equally weighted marks at distance $2t$ from each other, at
threshold one. The curve shows the missing fraction of the radius,
$1-\rho$, divided by the missing fraction of the volume, $D$. Both are
$t^2/2+O(t^4)$, so their ratio tends to one as the marks approach each
other (open circle).}
\label{fig:ratio}
\end{figure}
\FloatBarrier

\subsection*{A center for a large ball inside the region}
We now prove the upper bound in Theorem~\ref{thm:radius}. To find a large ball inside $E_1$ we need a good center. We choose it
by minimizing, over all points $z\in\R^3$, the \emph{cost}
$\int\log(1+|z-a|^2)\,d\mu(a)$. We write $J$ for the smallest value of
the cost:
\[
 J=\min_{z\in\R^3}\int\log(1+|z-a|^2)\,d\mu(a).
\]
The cost is a continuous function of $z$ and tends to infinity as
$|z|\to\infty$, so it attains its minimum. Let $z$ be a point where the cost attains its minimum. The gradient of
the cost vanishes there, so $\int(z-a)/(1+|z-a|^2)\,d\mu(a)=0$. Put
$M=\int(1+|z-a|^2)^{-1}d\mu(a)$. Jensen's inequality, applied to the
exponential function, gives $M\ge e^{-J}$.
Now take any $v$ with $|v|\le1$, and regard the quotient
$|z-a+v|^2/(1+|z-a|^2)$ as a function of the mark $a$. Since the cost
at $z$ equals $J$, the geometric mean of this quotient with respect to
$\mu$ is $e^{-J}G_\mu(z+v)^2$. The inequality between the geometric and
the arithmetic mean bounds it by the arithmetic mean of the quotient. The numerator equals
$|z-a|^2+2(z-a)\cdot v+|v|^2$. After division by $1+|z-a|^2$, the
middle term integrates to zero, because the gradient vanishes at $z$.
We obtain
\[
 e^{-J}G_\mu(z+v)^2
 \le\int\frac{|z-a+v|^2}{1+|z-a|^2}\,d\mu(a)
 =1-(1-|v|^2)M .
\]
Since $M\ge e^{-J}$, this gives $G_\mu(z+v)^2\le e^J-1+|v|^2$. The
right side is at most one when $|v|^2\le2-e^J$. So when $J<\log 2$,
the closed ball of radius $\sqrt{2-e^J}$ about $z$ is contained in $E_1$.
We now show that nearly maximal volume forces $J$ to be so small that
this ball gives $1-\rho\le D+o(D)$, with the same coefficient one in
front of $D$ as in the two-mark example.
It remains to prove that, as $D$ tends to zero through positive values,
\begin{equation}\label{eq:cost}
 \limsup\frac{J}{\gamma}\le2,\qquad \gamma=-\log(1-D).
\end{equation}
Indeed, \eqref{eq:cost} forces $J\to0$, and the ball above then gives
$1-\rho\le1-\sqrt{2-e^{J}}=J/2+O(J^2)$. Since also $\gamma/D\to1$, this
gives $\limsup(1-\rho)/D\le1$, the upper bound in Theorem~\ref{thm:radius}.

The proof of~\eqref{eq:cost} runs along a sequence of distributions,
indexed by $j$, with positive deficits tending to zero.
The ball just constructed has its center at $z$, a point where the cost
is smallest. Its radius $\sqrt{2-e^J}$ depends only on the smallest
cost $J$, so we never need to know where $z$ lies. We only need to show
that $J$ is small. Since $J$ is the smallest value of the cost, the
cost at any point we choose is at least $J$. If some point has cost
$C<\log2$, then $J\le C$, and the ball about $z$ has radius at least
$\sqrt{2-e^C}$. We therefore evaluate the cost at a well-chosen \emph{trial point}.
The proof works with a sequence of distributions of marks, indexed by
$j$, and constructs the trial point in two steps. In the first step we
change coordinates. We take a compact subset of the region of nearly
full volume, and divide all coordinates by $c_j$, the radius of the
ball that has the same Newtonian capacity as this subset. We then
choose a point $y_j$ about which the logarithmic moment of the
equilibrium measure of the subset is small, and translate $y_j$ to the
origin. A point with original position $b$ then has the coordinate
$a=b/c_j-y_j$. In these coordinates the equilibrium measures
concentrate near the unit sphere. In the second step we choose a point
$z_j$ near the new origin about which one quadratic lower bound for the
logarithmic moment holds for all marks near the origin. The trial point
is the point with coordinate $z_j$, that is, the point with original
position $c_j(y_j+z_j)$.

\subsection*{Equilibrium measure of a nearly maximal region}
Let $\mu_j^0$ be any sequence of such distributions with positive deficits
$D_j\to0$, and put $\gamma_j=-\log(1-D_j)$. The $j$th region has volume $\omega_3(1-D_j)=\omega_3e^{-\gamma_j}$,
which is larger than $\omega_3e^{-\gamma_j-\gamma_j^2}$. So, by inner
regularity of Lebesgue measure, we may choose a compact subset $K_j$ of
the $j$th region with $|K_j|\ge\omega_3 e^{-\gamma_j-\gamma_j^2}$.
Let $c_j$ be the radius of the ball with the same Newtonian capacity
as $K_j$, and let $\nu_j^0$ be the Newtonian equilibrium probability measure of $K_j$. With the
kernel $|x-a|^{-1}$, the equilibrium potential is at most $1/c_j$
everywhere~\cite[Appendix A, Lemma A.1]{clark}. Jensen's inequality
then gives $\int\log|x-a|\,d\nu_j^0(x)\ge\log c_j$ for every $a$.
The supports of $\mu_j^0$ and $\nu_j^0$ are bounded for each $j$, and the negative part of
$\log r$ is at most $1/r$. The potential bound therefore allows us to
exchange the order of integration by Fubini's theorem. Averaging over the marks gives
$\log c_j\le\int\log G_{\mu_j^0}\,d\nu_j^0\le0$, where the last
inequality holds because $K_j$ lies in the region. Thus $c_j\le1$.
On the other hand, the isocapacitary inequality gives
$c_j\ge (|K_j|/\omega_3)^{1/3}$. Together with $c_j\le1$ and the choice of $K_j$, this gives
\[
 0\le\beta_j=-\log c_j\le(\gamma_j+\gamma_j^2)/3 .
\]
The same argument applies to any compact subset of $E_1$ of positive
volume and shows that its volume is at most $\omega_3$. By inner regularity,
$|E_1|\le\omega_3$ for every compactly supported distribution of marks.

Write $\widetilde\mu_j,\widetilde\nu_j$ for the images of $\mu_j^0$ and $\nu_j^0$
under $x\mapsto x/c_j$. In these coordinates $x^*=x/c_j$ and
$a^*=a/c_j$ satisfy
\[
 |x^*-a^*|^{-1}=c_j|x-a|^{-1},\qquad
 \log|x^*-a^*|=\log|x-a|+\beta_j .
\]
In the scaled coordinates $\int|x-a|^{-1}\,d\widetilde\nu_j(x)\le1$.
Put $h_j(a)=\int\log|x-a|\,d\widetilde\nu_j(x)$. Then $h_j\ge0$ and
$\int h_j\,d\widetilde\mu_j\le\beta_j$. Since the average of $h_j$ over
the marks is at most $\beta_j$, there is a point $y_j$ with
$h_j(y_j)\le\beta_j+\gamma_j^2$. Let $\mu_j,\nu_j$ be the images of
$\mu_j^0,\nu_j^0$ under $T_j(x)=x/c_j-y_j$. Translation gives
\[
  g_j(a):=\int\log|x-a|\,d\nu_j(x)=h_j(a+y_j),\qquad
  \int g_j\,d\mu_j=\int h_j\,d\widetilde\mu_j\le\beta_j .
\]
In particular $g_j(0)=h_j(y_j)\le\beta_j+\gamma_j^2$. The point with
coordinate $a$ has original position $T_j^{-1}(a)=c_j(a+y_j)$.
The function $\phi(s)=\log s+s^{-1}-1$ is nonnegative, vanishes
only at one, and tends to infinity at both ends of $(0,\infty)$.
Since $\int\phi(|x-a|)\,d\nu_j(x)=g_j(a)+\int|x-a|^{-1}\,d\nu_j(x)-1$
and the middle integral is at most one, for each $a$
\[
 0\le \int\phi(|x-a|)\,d\nu_j(x)\le g_j(a).
\]
At $a=0$ the right side is at most $\beta_j+\gamma_j^2$, which tends to
zero. Outside any fixed annulus about the unit sphere, $\phi(|x|)$ is bounded
below by a positive constant. The mass of $\nu_j$ outside that annulus
therefore tends to zero.
The sequence $(\nu_j)$ is tight. Each weak limit is supported on the sphere, and,
because the Newtonian kernel is lower semicontinuous, its potential is at
most one everywhere. Its energy is therefore at most one. Among probability
measures supported on the unit sphere, the uniform probability $\sigma$
uniquely minimizes the energy, and its energy is
one~\cite[Appendix A]{clark}. Hence $\nu_j$ converges weakly to
$\sigma$.

\subsection*{Logarithmic moments about a common center}
The limiting sphere is the unit sphere about the point $y_j$, which is now the origin.
We now construct the point $z_j$. With $z_j$ we want one lower bound for $g_j(a)$, in terms of the
distance from $a$ to $z_j$, that holds both for marks $a$ near the
origin and for distant marks, so that we can average the bound over all
the marks.
For each sufficiently small fixed $\delta>0$ we seek points $z_j\to0$
such that, for every $a\in\R^3$,
\[
 g_j(a)\ge\bigl(1/6-O(\delta)-o_j(1)\bigr)\log(1+|a-z_j|^2).
\]
Here $j\to\infty$ at fixed $\delta$. In the original coordinates,
$c_j(y_j+z_j)$ will then be the trial point for $J_j$, the minimum
cost for $\mu_j^0$. The proof has three steps. A strict inequality on the
unit sphere gives the bound, uniformly, on each fixed annulus away from
zero. A separate estimate treats marks far from the origin. Near the
origin a second-derivative estimate selects the point $z_j$, and the
Lipschitz bound for $\log(1+|a|^2)$ lets us move the center of the first
two estimates to $z_j$.

Write
$H(s)=\int\log|\theta-se_1|\,d\sigma(\theta)$. For every $s>0$,
\begin{equation}\label{eq:sphere}
 H(s)>\tfrac16\log(1+s^2).
\end{equation}
Indeed, regard $H(|x|)$ as a radial function of $x\in\R^3$. Inside the
unit sphere its Laplacian is $\int|\theta-se_1|^{-2}\,d\sigma(\theta)$,
where $s=|x|$. By Jensen's inequality this is at least $1/(1+s^2)$,
since $\int|\theta-se_1|^2\,d\sigma(\theta)=1+s^2$.
The radial Laplacian of the right side of~\eqref{eq:sphere} equals
$1/(1+s^2)-(2/3)s^2/(1+s^2)^2$. The two functions and their first
derivatives vanish at zero, and the Laplacian of $H$ exceeds the other
Laplacian by at least $(2/3)s^2/(1+s^2)^2$. Integrating twice,
using $\Delta f=s^{-2}(s^2 f')'$, shows that the difference
$H(s)-\frac16\log(1+s^2)$ is positive and strictly increasing for
$0<s<1$. The function $H$ is continuous at $s=1$, by the identity
$|\theta-se_1|^2=(1-s)^2+s|\theta-e_1|^2$ and the integrability of the
logarithm on the sphere. Hence \eqref{eq:sphere} also holds at $s=1$. For $s>1$, the identity
$H(s)=\log s+H(1/s)$ gives
\[
 H(s)-\tfrac16\log(1+s^2)
 =H(1/s)-\tfrac16\log(1+s^{-2})+\tfrac23\log s>0 .
\]

Let $(a_j)$ be a sequence of points, one for each $j$, that converges
to a point $a\ne0$; these $a_j$ are not the marks of
Theorem~\ref{thm:volume}. Then $\liminf_j g_j(a_j)\ge H(|a|)$. Weak
convergence alone does not give this, because the logarithm is
unbounded below near its pole $a_j$. So fix $0<\eta<1$, write
$s=|x-a_j|$, and replace $\log s$ by the truncated function
$\max(\log s,\log\eta)$. This function is continuous and bounded
below, and the measures $\nu_j$ translated by $-a_j$ converge weakly to
$\sigma$ translated by $-a$. Hence the lower limit of the truncated
integrals is at least the truncated integral for $\sigma$, which is at
least $H(|a|)$. The truncation changes the integrand only where
$s<\eta$, and there the change is at most
$|\log s|\le C/\sqrt{s}\le C\sqrt{\eta}/s$. Since the inverse
distance has integral at most one against $\nu_j$, the truncation
raises each integral by at most $C\sqrt{\eta}$, uniformly in $j$ and in
the point $a_j$. Letting $\eta$ tend to zero proves the claim.

Fix $0<\delta<A$. For all sufficiently large $j$ we have
$g_j(a)\ge\frac16\log(1+|a|^2)$ throughout the annulus
$\delta\le|a|\le A$. Otherwise there would be points $a_j$ of the
annulus, for infinitely many $j$, with
$g_j(a_j)<\frac16\log(1+|a_j|^2)$. A subsequence would converge to a
point $a$ of the annulus, and the lower limit just proved would give
$H(|a|)\le\frac16\log(1+|a|^2)$, contrary to~\eqref{eq:sphere}.
The same bound holds for $|a|>A$ when $A$ is
large. Indeed $\nu_j(B_2)\to1$, where $B_2$ is the radius-two ball
about zero. For $|a|>3$,
\[
 g_j(a)\ge\nu_j(B_2)\log(|a|-2)-C\sqrt{\nu_j(B_2^c)} .
\]
Here the first term comes from $B_2$, where $|x-a|\ge|a|-2$. The second
term bounds the contribution of the complement of $B_2$: by the
Cauchy--Schwarz inequality and $(\log^-s)^2\le C/s$,
where $\log^-s=\max(0,-\log s)$, the negative part of the logarithm
contributes at most $C\sqrt{\nu_j(B_2^c)}$. As $|a|\to\infty$, the ratio $\log(|a|-2)/\log(1+|a|^2)$ tends to
$1/2$, which is larger than $1/6$, while $\nu_j(B_2)\to1$ and the error
term tends to zero. This proves the bound
for all $|a|\ge\delta$ once $j$ is sufficiently large.

For marks close to zero, we integrate $\phi(|x-a|)$ against $\nu_j$
only over the shell $1-\delta\le|x|\le1+\delta$, and we denote this
restricted integral by $F_j(a)$.
Since $\phi\ge0$, restricting the integral can only lower it, so
$0\le F_j\le g_j$.
On this shell the Hessian of the integrand is close to the orthogonal
projection onto the radial direction. Averaging these projections over
the sphere and applying Taylor's formula will give the coefficient
$1/6$. For $|a|\le\delta<1/8$ the integrand
has Hessian in $a$ equal to $\theta\theta^{\mathsf T}+O(\delta)$
in operator norm, with $\theta=x/|x|$. Indeed, put $s=|x-a|$ and
$u=(x-a)/s$. The Hessian has eigenvalue $\phi''(s)$ in direction
$u$ and $\phi'(s)/s$ in the orthogonal directions. On this shell
$|s-1|\le2\delta$ and $u=\theta+O(\delta)$. The stated estimate
follows from $\phi'(1)=0$ and $\phi''(1)=1$. The integral of $\theta\theta^{\mathsf T}$ against $\nu_j$ over the
shell tends to its integral against $\sigma$, because $\nu_j$ converges
weakly to $\sigma$ and $\sigma$ gives the boundary of the shell zero
mass. Rotational
symmetry makes this average a scalar matrix and its trace is one, so the
average is $I/3$. The quadratic term of Taylor's formula carries the factor $1/2$,
which turns $1/3$ into $1/6$.
Consequently, with $\delta$ fixed first and $j$ then tending to
infinity,
\[
 \nabla^2F_j\ge2b_j I\quad\text{on the ball }|a|\le\delta,\qquad
 b_j=\tfrac16-O(\delta)-o_j(1)>0 .
\]

Choose $z_j$ to minimize $F_j$ on the closed ball $|a|\le\delta$. Since
$z_j$ is a minimizer, the one-sided derivative of $F_j$ at $z_j$ along the
segment from $z_j$ to any point $a$ of the ball is nonnegative, even when
$z_j$ lies on the boundary of the ball.
Taylor's theorem along that segment gives
$F_j(a)\ge F_j(z_j)+b_j|a-z_j|^2$, and so, since $g_j\ge F_j$,
$g_j(a)\ge F_j(z_j)+b_j|a-z_j|^2$. Since $F_j(z_j)\ge0$, taking
$a=0$ gives $b_j|z_j|^2\le g_j(0)\to0$. At fixed small $\delta$,
$b_j$ stays bounded below by a positive constant, so $z_j\to0$.
Inside the ball, $s^2\ge\log(1+s^2)$ now gives the desired
logarithmic bound about $z_j$. Outside the ball, put
$L(a)=\log(1+|a|^2)$. This function is $1$-Lipschitz, so for
$|a|\ge\delta$,
\[
 L(a-z_j)\le L(a)+|z_j|\le(1+q_j)L(a),
 \qquad q_j=\frac{|z_j|}{\log(1+\delta^2)} .
\]
Thus, for $|a|\ge\delta$ and all sufficiently large $j$, the bound
$g_j(a)\ge\frac16L(a)$ proved above for $|a|\ge\delta$, which we call
the \emph{exterior bound}, gives $g_j(a)\ge L(a-z_j)/[6(1+q_j)]$. For fixed $\delta$, $q_j\to0$.
Set
\[
 k_j=\min\bigl\{b_j,\ 1/[6(1+q_j)]\bigr\}.
\]
The interior and exterior bounds together give, for every $a$,
\[
 g_j(a)\ge k_j\log(1+|a-z_j|^2).
\]
For fixed small $\delta$ the lower limit of $k_j$ as $j\to\infty$ is at
least $1/6-C\delta$, because $b_j=1/6-O(\delta)-o_j(1)$ and $q_j\to0$.

We bound $J_j$ by the cost at the trial point $c_j(y_j+z_j)$. A mark with
coordinate $a$ has original position $c_j(a+y_j)$, at distance
$c_j|a-z_j|$ from the trial point, and $c_j\le1$. Therefore
\[
 J_j\le\int\log(1+c_j^2|a-z_j|^2)\,d\mu_j(a)
 \le k_j^{-1}\int g_j\,d\mu_j\le\beta_j/k_j.
\]
Since $\beta_j\le(\gamma_j+\gamma_j^2)/3$, dividing by $\gamma_j$ and
taking the upper limit in $j$ at fixed $\delta$ gives
$\limsup_j J_j/\gamma_j\le(1/3)/(1/6-C\delta)$. Letting $\delta$ tend to
zero gives~\eqref{eq:cost}. The ball constructed above shows that the inradius $\rho_j$ for
$\mu_j^0$ is at least $\sqrt{2-e^{J_j}}$ once $J_j<\log2$. Together
with~\eqref{eq:cost} this gives
$\limsup_j(1-\rho_j)/D_j\le1$. In the example of two approaching marks
the ratio $(1-\rho)/D$ tends to one as $D\to0$, so for every $h>0$ the
supremum over $0<D\le h$ is at least one. This proves Theorem~\ref{thm:radius}. \qed

%% file: general_stability.tex
\section{How the inradius estimate depends on dimension}

The stability estimate of Theorem~\ref{thm:radius} holds in every
dimension $d\ge3$, with the coefficient $1/(d-2)$ in place of one.
The example of two marks already shows why the coefficient changes: the
inradius of the region of two marks does not depend on the dimension, but
the fraction of the volume that is missing does.

Place equal masses at $\pm t e_1$ with $0<t<1/\sqrt{2}$ and take
$R=1$. Every plane that contains the line through the marks cuts the
region in the same planar shape, whatever the dimension. As in
Figure~\ref{fig:ball}, a ball of radius $\sqrt{1-t^2}$ fits inside the
region, and the region fits inside a cylinder of that radius about the
line through the marks. So the inradius is $\sqrt{1-t^2}$ in every
dimension $d\ge2$. On each ray from the midpoint of the marks, the
equation of the boundary is a quadratic equation in $r^2$ with leading
coefficient one and constant term $t^4-1<0$. It has exactly
one positive root $r(\theta)^2$. Thus on each ray the region occupies
$0\le r\le r(\theta)$, and the volume fraction is the spherical mean
of $r(\theta)^d$.

\begin{theorem}\label{thm:all-dimensions}
Fix $d\ge3$ and $R>0$. For a compactly supported probability measure
$\mu$ on $\R^d$, define $G_\mu,E_R,\rho$ as in
Theorem~\ref{thm:radius}, and put $D=1-|E_R|/(\omega_d R^d)$.
Then
\[
 \lim_{h\downarrow0}\ \sup_{\mu:\,0<D\le h}\frac{1-\rho/R}{D}
 =\frac{1}{d-2}.
\]
The same limit holds if the supremum is taken only over finite sets of
equally weighted marks.
\end{theorem}

\begin{proof}
By rescaling we may take $R=1$. Write $k=d-2$. The argument that produced
the inscribed ball before~\eqref{eq:cost} uses only the Euclidean inner
product and Jensen's inequality, so it holds in $\R^d$ as well: with
$J=\min_z\int\log(1+|a-z|^2)\,d\mu(a)$,
it again gives $\rho\ge\sqrt{2-e^J}$ whenever $J<\log2$. Since
$1-\sqrt{2-e^J}=J/2+O(J^2)$, it suffices to prove that
$\limsup J/\gamma\le2/k$, where $\gamma=-\log(1-D)$. This gives the
coefficient $1/k$ for the loss of radius.

Take any sequence $\mu_j^0$ of compactly supported distributions of marks with positive deficits $D_j\to0$.
Write $\gamma_j=-\log(1-D_j)$, and let $J_j$ be the smallest cost for $\mu_j^0$.
Choose a compact set $K_j\subset E_1$ of volume at least
$\omega_d e^{-\gamma_j-\gamma_j^2}$. Let $c_j$ be the radius of the ball
with the same Newtonian capacity as $K_j$, and let $\nu_j^0$ be the
Newtonian equilibrium probability measure of $K_j$. With the kernel
$|x-a|^{-k}$, the potential of $\nu_j^0$ is at most
$c_j^{-k}$ everywhere~\cite[Appendix A]{clark}. By Jensen's inequality,
\[
 -k\int\log|x-a|\,d\nu_j^0(x)
 \le \log\int |x-a|^{-k}\,d\nu_j^0(x)\le-k\log c_j .
\]
Hence $\int\log|x-a|\,d\nu_j^0(x)\ge\log c_j$ for every $a$. Averaging
this inequality over the marks gives
$\log c_j\le\int\log G_{\mu_j^0}\,d\nu_j^0\le0$, where the last
inequality holds because $K_j$ lies in $E_1$. As in dimension three, the
bound on the potential controls the negative part of the logarithm and
justifies the exchange of the two integrals. By the isocapacitary
inequality,
\[
 0\le\beta_j=-\log c_j\le(\gamma_j+\gamma_j^2)/d .
\]
We use the same coordinates as in the three-dimensional proof. Let
$\widetilde\mu_j,\widetilde\nu_j$ be the images of $\mu_j^0$ and
$\nu_j^0$ under the dilation $x\mapsto x/c_j$. At every point $a$ the
potential of $\widetilde\nu_j$ with kernel $|x-a|^{-k}$ is at most one,
and the logarithmic moment
$h_j(a)=\int\log|x-a|\,d\widetilde\nu_j(x)$ is nonnegative.
The average of $h_j$ over the marks satisfies
$\int h_j\,d\widetilde\mu_j\le\beta_j$, so there is a point $y_j$ with
$h_j(y_j)\le\beta_j+\gamma_j^2$. Define $\mu_j,\nu_j$ as the images of
$\mu_j^0,\nu_j^0$ under $T_j(x)=x/c_j-y_j$. In these coordinates
\[
 g_j(a):=\int\log|x-a|\,d\nu_j(x)=h_j(a+y_j),\qquad
 \int g_j\,d\mu_j=\int h_j\,d\widetilde\mu_j\le\beta_j .
\]
Thus $g_j(0)\le\beta_j+\gamma_j^2$. The point $z_j$ chosen below gives
the trial point $T_j^{-1}(z_j)=c_j(z_j+y_j)$ for the original
distribution. As in dimension three, the cost at the trial point is
only an upper bound for the smallest cost $J$; the inscribed ball itself
is centered at a point where the cost is smallest.

The function
\[
 \phi_k(s)=\log s+\frac{s^{-k}-1}{k}
\]
is nonnegative, vanishes only at $s=1$, and tends to infinity at both ends
of $(0,\infty)$. For every $a$ we have
$\int\phi_k(|x-a|)\,d\nu_j(x)\le g_j(a)$. At $a=0$ the right side is at
most $\beta_j+\gamma_j^2$, which tends to zero. Outside any fixed annulus
about the unit sphere, $\phi_k(|x|)$ is bounded below by a positive
constant, so the mass of $\nu_j$ outside that annulus tends to zero.
Every weak limit of $\nu_j$ is therefore supported on the unit
sphere. Because the kernel $|x-a|^{-k}$ is lower semicontinuous, the
potential of the limit is at most one everywhere, and hence its energy is
at most one. Among probability
measures supported on the unit sphere, the uniform probability $\sigma$
uniquely minimizes this energy, with value
one~\cite[Appendix A]{clark}. Therefore $\nu_j$ converges weakly to
$\sigma$.

Put $\alpha=k/(2d)$. We claim that, for any sufficiently small fixed
$\delta>0$, there is a point $z_j$ such that for every $a$
\begin{equation}\label{eq:common-d}
 g_j(a)\ge\bigl(\alpha-O_d(\delta)-o_j(1)\bigr)
                         \log(1+|a-z_j|^2).
\end{equation}
Here $o_j(1)\to0$ with $\delta$ held fixed. For $|a|\ge\delta$ we need
the bound for all such $a$ at once, however far away they are. For
$|a|\le\delta$ a second-derivative estimate will determine the center $z_j$.

First let $H(s)=\int\log|\theta-se_1|\,d\sigma(\theta)$, with $e_1$ the
first coordinate unit vector. For $0<s<1$ the radial Laplacian of $H$
is $k\int|\theta-se_1|^{-2}\,d\sigma(\theta)\ge k/(1+s^2)$.
The radial Laplacian of $\alpha\log(1+s^2)$ equals
\[
 \frac{k}{1+s^2}-\frac{2k}{d}\frac{s^2}{(1+s^2)^2}.
\]
Both functions and their first radial derivatives vanish at zero.
Integrating the difference of the radial Laplacians twice shows that
$H(s)-\alpha\log(1+s^2)$ is positive and strictly increasing on $(0,1)$.
The function $H$ is continuous at $s=1$, because the logarithmic
singularity is integrable on the sphere; this follows
from $|\theta-se_1|^2=(1-s)^2+s|\theta-e_1|^2$.
For $s>1$ we use the identity $H(s)=\log s+H(1/s)$: the difference
$H(s)-\alpha\log(1+s^2)$ equals the same difference at $1/s$ plus
$(1-2\alpha)\log s$, and both terms are positive.
Thus $H(s)>\alpha\log(1+s^2)$ for every $s>0$.

If $a_j\to a\ne0$, then $\liminf g_j(a_j)\ge H(|a|)$. As in dimension
three, this follows by truncating the logarithm and taking weak limits.
Indeed for $0<s<\eta<1$ we have
$|\log s|\le C_k s^{-k/2}\le C_k\eta^{k/2}s^{-k}$, so the truncation
changes each integral by at most $C_k\eta^{k/2}$, uniformly in $j$ and in the center.
Since $H(s)>\alpha\log(1+s^2)$ and the annulus is compact, the argument
by contradiction used in dimension three gives
$g_j(a)\ge\alpha\log(1+|a|^2)$ on any fixed annulus
$\delta\le|a|\le A$ for large $j$. Now let $B_2$ be the ball of radius
two about zero. If $|a|>A>3$, then $|x-a|\ge|a|-2$ for $x$ in $B_2$, and
splitting the integral over $B_2$ and its complement gives
\[
 g_j(a)\ge\nu_j(B_2)\log(|a|-2)-C_k\sqrt{\nu_j(B_2^c)} .
\]
The last term comes from the Cauchy--Schwarz inequality and
$(\log^-s)^2\le C_k s^{-k}$, as in dimension three. Since $\nu_j(B_2)\to1$ and
$\log(s-2)/\log(1+s^2)\to1/2>\alpha$, one can first choose $A$ and
then $j$ large enough that $g_j(a)\ge\alpha\log(1+|a|^2)$ for every
$|a|>A$.

Next restrict $\int\phi_k(|x-a|)\,d\nu_j(x)$ to
$1-\delta\le |x|\le1+\delta$ and call the result $F_j(a)$.
For $|a|\le\delta<1/8$, its integrand has Hessian
$k\theta\theta^{\mathsf T}+O_d(\delta)$, where $\theta=x/|x|$.
Indeed the Hessian at distance $s=|x-a|$ has radial eigenvalue
$\phi''_k(s)$ and tangential eigenvalues $\phi'_k(s)/s$. The projection
onto the radial line differs from $\theta\theta^{\mathsf T}$ by
$O(\delta)$ in operator norm, and
$\phi'_k(1)=0$, $\phi''_k(1)=k$. The annular integral of
$\theta\theta^{\mathsf T}$ tends to $I/d$ by rotational symmetry of
$\sigma$ and weak convergence. Thus $\nabla^2 F_j\ge2b_j I$ with
$b_j=\alpha-O_d(\delta)-o_j(1)>0$ for fixed small $\delta$ and large
$j$. Let $z_j$ be a point where $F_j$ is smallest on the closed ball
$|a|\le\delta$. Since $z_j$ is a minimizer, the one-sided derivative of
$F_j$ at $z_j$ along the segment to any point $a$ of the ball is
nonnegative, and Taylor's theorem along that segment gives
$g_j(a)\ge F_j(z_j)+b_j|a-z_j|^2$ throughout the ball. Taking
$a=0$ gives $b_j|z_j|^2\le g_j(0)\to0$, so $|z_j|\to0$. Since
$s^2\ge\log(1+s^2)$, this proves~\eqref{eq:common-d} for
$|a|\le\delta$. For $|a|\ge\delta$, the function
$L(a)=\log(1+|a|^2)$ is $1$-Lipschitz and $L(a)\ge\log(1+\delta^2)$, so
$L(a-z_j)\le L(a)+|z_j|\le[1+|z_j|/\log(1+\delta^2)]\,L(a)$.
Together with the bound $g_j(a)\ge\alpha L(a)$ for $|a|\ge\delta$, this
proves~\eqref{eq:common-d} there as well.

Write $b$ for the positive coefficient on the right
of~\eqref{eq:common-d} at fixed $j,\delta$. Returning to the original
coordinates multiplies all distances by $c_j\le1$. The cost at the
trial point $c_j(y_j+z_j)$ therefore gives
\[
 J_j\le\int\log(1+c_j^2|a-z_j|^2)\,d\mu_j(a)
     \le b^{-1}\int g_j\,d\mu_j\le\beta_j/b .
\]
Divide by $\gamma_j$, take $j\to\infty$,
and then let $\delta$ tend to zero. This gives
$\limsup J_j/\gamma_j\le1/(d\alpha)=2/k$, and the bound
$\rho_j\ge\sqrt{2-e^{J_j}}$ then gives $\limsup(1-\rho_j)/D_j\le1/k$.

For the reverse bound, put equal masses at $\pm t e_1$. As shown before
the theorem, $\rho=\sqrt{1-t^2}$ for
$0<t<1/\sqrt2$ in every dimension $d\ge2$. For a unit vector $\theta$ put
$u=\theta\cdot e_1$. The equation of the boundary is the same as in
dimension three and gives $r^2=1+(2u^2-1)t^2+O(t^4)$ uniformly in $u$.
The volume fraction is now the spherical mean of $r^d=(r^2)^{d/2}
=1+\tfrac d2(2u^2-1)t^2+O_d(t^4)$, and the mean of $u^2$ is $1/d$.
Thus $D=(d-2)t^2/2+O_d(t^4)$, whereas $1-\rho=t^2/2+O(t^4)$.
The ratio $(1-\rho)/D$ therefore tends to $1/(d-2)$ as $t\to0$. So for
every $h>0$ the supremum is at least $1/(d-2)$, even when it is taken only
over finite sets of equally weighted marks.
\end{proof}

At threshold one, Theorem~\ref{thm:all-dimensions} also gives the sharp
lower bound for the inradius when the loss of volume is prescribed. Write
$I_d(\varepsilon)$ for the infimum of $\rho$ over all distributions of
marks with $0\le D\le\varepsilon$. We show that
$I_d(\varepsilon)=1-\varepsilon/(d-2)+o(\varepsilon)$ as $\varepsilon$
tends to zero.

First let $D=0$. Keep the distribution fixed, and choose compact subsets
$K_j\subset E_1$ whose volumes tend to $\omega_d$ from below. In the
proof above we may take $1/j$ as the tolerance in the choice of $K_j$,
so that $0\le\beta_j\le(1/j+1/j^2)/d$. The estimate $J\le\beta_j/b$, in
which $b$ stays bounded away from zero for each fixed small $\delta$,
then gives $J=0$. The integrand in the definition of $J$ is zero only at
the minimizing center and positive everywhere else. So the whole
distribution sits at that point: it is a point mass, and $\rho=1$.

Now let $0<D\le\varepsilon$. By Theorem~\ref{thm:all-dimensions}, the loss
$1-\rho$ is at most $(1/(d-2)+o(1))\varepsilon$. Two equally weighted
marks attain this loss to first order, for every sufficiently small
$\varepsilon>0$. Indeed, by the radial volume formula their deficit $D(t)$
is a continuous function of $t$. It is zero at $t=0$ and exceeds
$\varepsilon$ at $t=2\sqrt{\varepsilon/(d-2)}$, so $D(t)=\varepsilon$ for
some $t$ in between. The two expansions above then give
$1-\rho=\varepsilon/(d-2)+O(\varepsilon^2)$, with a constant that depends
only on $d$. Hence $I_d(\varepsilon)=1-\varepsilon/(d-2)+o(\varepsilon)$.

Two marks in the plane show why Theorem~\ref{thm:all-dimensions} requires
$d\ge3$. In the plane, write a point in polar coordinates about the
midpoint of the marks, with $u=\cos\theta$. The boundary of the region of
two marks is then given by
$r^2=t^2\cos(2\theta)+\sqrt{1-t^4\sin^2(2\theta)}$.
The mean of $r^2$ over the angle $\theta$ is the area fraction, hence
$D=t^4/4+O(t^8)$, while $1-\rho=t^2/2+O(t^4)$. Thus
$1-\rho\sim\sqrt D$ as $t$ tends to zero. So already for two marks in the
plane, the fractional loss of inradius is not bounded by a constant times
the fractional loss of area.

%% file: power_means.tex
\section{Which distance means satisfy the volume bound?}

The geometric mean in Erd\H{o}s's question belongs to a one-parameter
family. Given the finite marks and positive weights of
Theorem~\ref{thm:volume}, define
\[
 M_p(x)=
 \begin{cases}
  \bigl(\sum_j w_j |x-a_j|^p\bigr)^{1/p}, & p\ne0,\\
  \prod_j |x-a_j|^{w_j}, & p=0 .
 \end{cases}
\]
For $p<0$ we set $M_p=0$ at a mark, which is the limit of $M_p(x)$ as $x$
approaches the mark. For fixed $x$, the weighted power mean $M_p(x)$ is
nondecreasing in $p$. We show that $2-d$, the exponent of the Newtonian
kernel, is the smallest exponent for which the volume bound of
Theorem~\ref{thm:volume} holds for every configuration.
In three dimensions this exponent is $-1$. The geometric mean ($p=0$),
which is the mean in Erd\H{o}s's question, satisfies the volume bound.
For $p<-1$, two equally weighted marks that are sufficiently close give,
at $R=1$, a volume greater than that of the unit ball.

\begin{theorem}\label{thm:power}
Fix $d\ge3$ and $p\in\R$. The inequality
\[
 |\{M_p\le R\}|\le\omega_dR^d
\]
holds for all finite configurations, positive weights of sum one and
$R>0$ if and only if $p\ge 2-d$. In this range, for each $R>0$,
equality holds exactly when all the marks coincide.
For every $p<2-d$, two equally weighted marks suffice to violate
the inequality.
\end{theorem}

\subsection*{Consequences of earlier inequalities}
For $-d<p<0$ put $s=d+p$; thus $p$ is the exponent of the distance and
$s$ is the order of the Riesz potential.
For $2\le s<d$, the sharp weak estimate of Tang and
Wang~\cite[Theorem~1.1]{tang} gives
$|\{V>\lambda\}|\le\omega_d\lambda^{-d/(d-s)}$ for $\lambda>0$,
where $V$ is the potential of a probability density with the kernel
$|x|^{s-d}$, without a normalizing constant. To apply the estimate to
finitely many marks, replace the point mass at each mark $a_j$ by $w_j$
times a smooth probability density supported in a small ball about
$a_j$, and let the radii of the balls tend to zero. The sum of these
densities is a probability density. Away from the marks, the resulting potentials
converge to the potential of the marks,
$V_{\rm at}(x)=\sum_j w_j|x-a_j|^p$.
By Fatou's lemma, the same bound holds for the strict superlevel sets
$\{V_{\rm at}>\lambda\}$. As positive thresholds increase to $\lambda$,
these strict superlevel sets decrease to $\{V_{\rm at}\ge\lambda\}$, and
their volumes are finite, so the bound holds for
$\{V_{\rm at}\ge\lambda\}$ as well. For $s=2$ this is the volume bound
for $M_{2-d}$. Since $M_p$ is nondecreasing in $p$, the bound follows for
every $p\ge2-d$.

For $2-d<p<0$, the statement that equality forces the marks to coincide
also follows from Clark and
Laugesen~\cite[Theorem~1.1(iii)--(iv)]{clark}. Let
$K=\{M_p\le R\}$, let $c$ be the radius of the ball with the same
Newtonian capacity as $K$, and let $\nu$ be the Newtonian equilibrium
probability measure of $K$. On $K$ we have
$\sum_j w_j|x-a_j|^p\ge R^p$, because $p<0$. Part (iii), applied at each
mark, gives $\int_K|x-a_j|^p\,d\nu(x)\le c^p$. Hence
\[
 R^p\le\sum_j w_j\int_K |x-a_j|^p\,d\nu(x)\le c^p .
\]
Thus $c\le R$. If the volume of $K$ equals $\omega_dR^d$, then $c=R$ by
the isocapacitary inequality, and each of the inequalities from part (iii)
is an equality. By part (iv), $K$ then contains the whole sphere of radius
$R$ about each mark. Choose a unit vector
$u$, and among the marks choose one, $a$, for which $u\cdot a$ is largest.
At the point $a+Ru$, every distance to a mark is at least $R$, and the
distance to any mark at a different point is greater than $R$.
Since $p<0$, if the marks do not all coincide then
$\sum_jw_j|a+Ru-a_j|^p<R^p$, so $a+Ru$ is not in $K$. This contradicts
the fact that $K$ contains the sphere of radius $R$ about $a$.
Finally, for $p'\ge p$ we have $M_{p'}\ge M_p$, so
$\{M_{p'}\le R\}$ is contained in $\{M_p\le R\}$, and the strict volume
bound for marks that do not all coincide holds for all larger exponents as well.

At $p=2-d$, write $\lambda=R^{2-d}$ and $U(x)=\sum_j w_j|x-a_j|^{2-d}$, with
$U=+\infty$ at each mark. Let $K=\{U\ge\lambda\}$ and $\Omega=\{U>\lambda\}$.
The inequality of part (iii) includes $p=2-d$, so the ball with the same
capacity as $K$ has radius at most $R$. At this exponent, however,
equality in part (iii) at a mark says only that the equilibrium potential
of $K$ at the mark equals the equilibrium energy of $K$.
Each mark is an interior point of $K$, and the equilibrium potential
takes this value at every interior point of $K$. So this equality
holds at every mark even when the marks are distinct, and
it cannot by itself force the marks to coincide.
To show that the marks coincide we use instead the equality case of the
isocapacitary inequality~\cite[\S1.1]{capacity}.
The level set $\{U=\lambda\}$ has volume zero, because $U$ is analytic
away from the marks. If $|K|=\omega_dR^d$, then
$|\Omega|=\omega_dR^d$ as well. Let $B_R$ be a ball of radius $R$. The
isocapacitary inequality and the monotonicity of Newtonian capacity give
\[
 \operatorname{cap}(B_R)\le\operatorname{cap}(\Omega)
 \le\operatorname{cap}(K)\le\operatorname{cap}(B_R).
\]
Hence, by the equality case, $\Omega$ agrees with a ball of radius $R$ up
to a set of volume zero.
This argument applies even when $\lambda$ is a critical value of $U$.

To see why this determines the marks, suppose more generally that
$\{U>\lambda\}$ agrees with an open ball $B(z,b)$ up to a set of volume
zero. Then every mark lies in the open ball. Indeed, a neighborhood of
each mark lies in $\{U>\lambda\}$, whereas every neighborhood of a point
on or outside the sphere $|x-z|=b$ contains a set of positive volume
outside the ball. Next, $U=\lambda$ at each point of the sphere. Indeed,
if $U>\lambda$ at such a point, then by continuity $U>\lambda$ on a
neighborhood of it, which contains a set of positive volume outside the
ball; and if $U<\lambda$ there, then $U<\lambda$ on a neighborhood, which
contains a set of positive volume inside the ball. Since all the marks
are inside the ball, $U$ is harmonic outside the ball, equals $\lambda$
on the sphere, and tends to zero at infinity. By uniqueness for the
exterior Dirichlet problem,
\begin{equation}\label{eq:exterior-ball}
 U(x)=\lambda\,b^{d-2}|x-z|^{2-d}\qquad (|x-z|>b).
\end{equation}
Both sides are harmonic on the complement of $z$ and the marks, which is
connected, so by analytic continuation the identity holds on that whole
set. If a mark lay at a point other than $z$, the left side would tend to
infinity at that mark, because its weight is positive, while the right
side would stay bounded. Thus all marks
coincide at $z$. Taking $b=R$ completes the deduction.

Now let $p<2-d$ and put $q=-p>d-2$. Consider $n$ equally weighted marks
$a_1,\ldots,a_n$ in the closed unit ball. For each placement of the
marks, take the minimum over all points $x$ of that ball of
$n^{-1}\sum_j|x-a_j|^{-q}$, and let $P_n$ be the supremum of this minimum
over all placements. Erd\'elyi and Saff~\cite[Theorem~3.2]{polarization}
show that $P_n\to\infty$ when $q\ge d$, and that for $d-2<q<d$ the
limit of $P_n$ is
\[
 \frac{\Gamma((d-q)/2)\Gamma(1+q/2)}{\Gamma(d/2)}>1 .
\]
To see that this quotient exceeds one, note that it equals one at
$q=d-2$ and that its derivative in $q$ is positive on $d-2<q<d$,
because the logarithmic derivative of $\Gamma$ is strictly
increasing and $1+q/2>(d-q)/2$. Thus in both ranges there are a number $n$
and a placement of $n$ equally weighted marks for which the minimum above
is some number $P>1$. For this placement, $M_{-q}\le P^{-1/q}$ throughout
the unit ball. Put $R=P^{-1/q}<1$. Then the set $\{M_{-q}\le R\}$
contains the unit ball, so its volume is at least $\omega_d$, which is
greater than $\omega_d R^d$.

\begin{proof}[Direct flux proof and two-mark counterexamples]
Use the Newtonian potential $U$, the superlevel volume $W(\lambda)$, and
the equal-volume radius $r(\lambda)$ from the flux proof of
Theorem~\ref{thm:volume}. That argument proves that
$r(\lambda)^{2-d}-\lambda$ is nondecreasing and has limit zero as $\lambda$ tends to zero.
At the endpoint $p=2-d$ we have $M_{2-d}=U^{1/(2-d)}$, so
$\{M_{2-d}\le R\}=\{U\ge R^{2-d}\}$. To prove the strict inequality at
this exponent we examine when equality holds in the isoperimetric inequality.

Suppose that $\lambda>0$ is a regular value of $U$ and that equality
holds in the isoperimetric inequality for $\{U>\lambda\}$. Then
$\{U>\lambda\}$ is a ball up to a set of volume zero. By the
identity~\eqref{eq:exterior-ball} and the argument that follows it,
every mark then lies at the center of that ball.

Consequently, if the marks do not all coincide, the isoperimetric
inequality is strict at every regular value. It follows that $(r^{2-d})'>1$ almost
everywhere on $(0,\infty)$. By local absolute continuity,
$r(\lambda)^{2-d}-\lambda$ is strictly increasing there. Its limit at zero is
zero, so $r(\lambda)^{2-d}>\lambda$ for every $\lambda>0$. Set $\lambda=R^{2-d}$ to obtain
$|\{M_{2-d}\le R\}|<\omega_d R^d$. Since $\{M_p\le R\}$ is contained
in $\{M_{2-d}\le R\}$ for $p\ge2-d$, the same strict bound holds for
every $p\ge2-d$. If all marks coincide at $a$,
then $M_p(x)=|x-a|$ and the set $\{M_p\le R\}$ is the ball of radius $R$ about $a$.

For the converse, fix $p<2-d$, take $R=1$, and put equal weights
at $\pm t e_1$ with $0<t<1/2$. By the triangle inequality, the set
$\{M_p\le1\}$ contains the ball of radius $1-t$ and lies in the ball of
radius $1+t$, both about the origin. On each ray from the origin, both
distances to the marks increase strictly once the distance from the origin
exceeds $t$. Each ray therefore meets the boundary of the set at exactly
one point, at a distance $r=r(\theta)$ from the origin with
$1-t\le r\le1+t$.
For the direction $\theta$ put $u=\theta\cdot e_1$, and put $h=t/r$. The mean of
the $p$th powers of the two distances at the point $r\theta$ is
\[
 \frac{r^p}{2}\bigl((1-2uh+h^2)^{p/2}+(1+2uh+h^2)^{p/2}\bigr)
 =r^p\left[1+\frac p2\{1+(p-2)u^2\}h^2+O_p(h^4)\right].
\]
The terms with odd powers of $h$ cancel, because the two brackets differ
only in the sign of $uh$; the error is uniform in $|u|\le1$ for small $t$.
At $t=0$ the derivative of the left side with respect to $r$ at $r=1$
equals $p\ne0$. So we can solve the boundary equation, in which the left
side equals one, and obtain, uniformly in the direction,
\[
 r=1-\tfrac12\{1+(p-2)u^2\}t^2+O_p(t^4).
\]
Averaging $r^d$ over the sphere, and using that the spherical mean of $u^2$ is $1/d$, gives
\[
 \frac{|\{M_p\le1\}|}{\omega_d}
    =1-\tfrac12(d+p-2)t^2+O_{p,d}(t^4)>1
\]
for all sufficiently small positive $t$. On the annulus
$1-t\le r\le1+t$ both distances to the marks are at least $1-2t>0$, so
the expansion is valid for each fixed $p<2-d$.
\end{proof}